\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,graphicx,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deepsea}{RGB}{19,79,115}
\definecolor{lagoon}{RGB}{14,117,108}
\definecolor{ochre}{RGB}{161,76,28}
\definecolor{mist}{RGB}{238,245,248}
\usepackage[colorlinks=true,linkcolor=deepsea,citecolor=lagoon,urlcolor=deepsea,pdfauthor={Eren Ercan}]{hyperref}
\newcommand{\reslink}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\maprow}[3]{\reslink{#1}& #2 & #3\\[2pt]}
\newenvironment{resultmap}{\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\small\textsc{Table of results}\par\smallskip
\begin{tabular}{@{}p{.073\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule\textbf{Link}&\textbf{Hypotheses}&\textbf{Conclusion}\\\midrule}
{\bottomrule\end{tabular}\end{minipage}\par\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\im}{\operatorname{im}}

\title[Integral Smith forms of Varchenko matrices]{Integral Smith forms of Varchenko matrices\\
for simple oriented matroids and the first nonprincipal determinantal ideal}
\author[Eren Ercan]{Eren Ercan}
\email{eren321@gmail.com}
\date{29 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Integral Smith forms of Varchenko matrices for simple oriented matroids and the first nonprincipal determinantal ideal}}
\begin{document}
\begin{abstract}
For a finite simple oriented matroid, the equal-parameter Varchenko
matrix has a Smith normal form over $\Z[q]$ if and only if the matroid
is uniform. At either endpoint and every prime $p$, including two,
the local obstruction is a proper connected flat of cardinality
divisible by $p$. We determine the first nonprincipal minor ideal
from the least rank of such flats, their cardinalities and beta
invariants. We also classify local Smith forms and determine the first nonprincipal ideal for arbitrary positive integer lengths. Two unequal valuation levels can already obstruct a Boolean arrangement. Oppositely ordered flags give a unit pairing in every
degree, including in characteristic two. Whenever the local Smith form exists, we give its whole diagonal. We prove the integral uniform case
by lifting generators of the top quotient while preserving the
lower powers of $1-q^2$. For finite Coxeter systems the resulting
list consists of Boolean systems and individual dihedral systems.
\end{abstract}
\maketitle
\tableofcontents
\begin{resultmap}
\maprow{global}{Simple oriented matroid}{Integral Smith form is equivalent to uniformity.}
\maprow{cx:localideal}{Any prime at $q=1$ or $-1$}{The first nonprincipal ideal is a power of $1-q^2$ times $(p^e,1-q^2)$. Otherwise all factors are given.}
\maprow{arb}{Arbitrary positive lengths}{Local classification and first failed ideal from valuations and flat sums.}
\maprow{flag}{Independent labels in any rank}{Opposite flags give a unit entry after taking a pair of differences.}
\maprow{top}{No proper connected flat of size divisible by $p$}{A single divisor accounts for the top layer, including all powers of $p$.}
\maprow{lift}{Uniform matroid}{Integral generator changes preserve the powers in the full presentation.}
\maprow{cx:classification}{Finite Coxeter systems}{Boolean and dihedral classification.}
\end{resultmap}
\section{Which arrangements have integral Smith forms?}

Let $\mathcal M$ be a finite simple oriented matroid of rank $r$ on $h$
elements. Real central arrangements of distinct hyperplanes are the
representable examples. The topes are maximal sign vectors, or chambers
in the real case. Put $V_{CD}=q^{|\operatorname{Sep}(C,D)|}$ where
the separation set lists opposite signs. All flats below are sets of
labels, so a proper flat excludes the full ground set. The size of the
flat corresponding to a geometric intersection counts the hyperplanes
containing it. A flat is connected if its restriction is connected.
Write $b_i=\sum_{\rank X=i}|\mu(\varnothing,X)|$ for the unsigned
Whitney numbers of the first kind. Set
\[
 E=1-q^2,\qquad T_m=1+q^2+\cdots+q^{2m-2}.
\]
We use the usual beta invariant $\beta_X=(-1)^{\rank X-1}
\chi'_{\mathcal M|X}(1)$ for nonempty flats, and $\beta$ for the full
matroid. It is positive precisely on connected restrictions
\cite{OM}. We treat the empty matroid by $V=(1)$.

\begin{theorem}\label{global}
The matrix $V$ has a Smith form over $\Z[q]$ if and only if every set
of at most $r$ labels is independent. For $h=r$ the entries are
$E^j$ with multiplicities $\binom rj$. For $2\le r<h$ the list is
\[
 E^j\ \left[\binom hj\right]\ (0\le j<r),\quad
 E^r\ \left[\binom{h-2}{r-2}\right],\quad
 E^rT_h\ \left[\binom{h-2}{r-1}\right],
\]
where brackets indicate multiplicity.
\end{theorem}

\begin{theorem}\label{cx:localideal}
For a nonempty matroid let $R=\Z[q]_{(p,q-\epsilon)}$ for any prime $p$ and
$\epsilon=\pm1$. If no proper connected flat has cardinality divisible
by $p$, the Smith entries over $R$ are
\[
 E^i\ [b_i]\ (i<r),\qquad E^r\ [b_r-\beta],\qquad E^rT_h\ [\beta].
\]
Otherwise let $k$ be the minimum rank of a proper connected flat
with $p\mid |X|$. Let $\mathcal D$ be the set of all such flats of
rank $k$, and put
\[
 e=\min_{X\in\mathcal D} v_p(|X|),\qquad
 u=b_k-\sum_{X\in\mathcal D}\beta_X,\quad
 j=1+u+\sum_{i<k} b_i,\qquad a=k(u+1)+\sum_{i<k}i b_i .
\]
The first nonprincipal ideal over $R$ is
\begin{equation}\label{eq:ideal}
 I_j(V)R=E^a(p^e,E)R .
\end{equation}
For sizes less than $j$ the ideals are generated by initial products
of the list $E^i$ repeated $b_i$ times for $i<k$, then $E^k$ repeated
$u$ times.
\end{theorem}

When $p=2$, the factor $E$ in the residual ideal matters. For example
a fourfold pencil with an independent hyperplane gives
$I_{12}=E^{17}(4,E)$ locally at two. Here $b_1=5$, $b_2=7$, $u=5$ and the only obstructing flat has size four, so $e=2$. For example, at $q=3$ the twelfth minor ideal has $2$-adic valuation $17\cdot3+2=53$.
For $p$ odd the residual ideal is $(p^e,q-\epsilon)$.
The first affected ideal is determined without calculating a single
large minor.

A nonuniform matroid has a circuit of size at most $r$. Its closure
is proper and connected, since every extra element on the closure
is joined by a circuit to the original one. A prime dividing its size
gives the negative implication of Theorem~\ref{global}. Conversely
every proper flat of a uniform matroid is independent.
The integral lift in Theorem~\ref{lift} proves the positive implication.
The positive diagonal was also obtained in the author's work on uniform matroids \cite{uniform}. We give a direct lift here using changes of generators adapted to the graded row factors. The classification of reflection systems below incorporates the argument of \cite{cox}.

\subsection{Finite reflection arrangements}

For a finite Coxeter system $(W,S)$, let
\[
 M_W(q)=\bigl(q^{\ell(w^{-1}v)}\bigr)_{w,v\in W}.
\]
This is the equal-parameter Varchenko matrix of its real reflection
arrangement. A Smith form over a commutative ring is an equivalence
under invertible row and column operations to a diagonal matrix
whose entries form a divisibility chain. Existence over $\Q[q]$
does not imply existence over $\Z[q]$.

\begin{theorem}[Complete integral classification]\label{cx:classification}
The matrix $M_W(q)$ has a Smith form over $\Z[q]$ if and only if
the Coxeter system is
\[
                  A_1^r\quad(r\ge0),\qquad\text{or}\qquad
                  I_2(m)\quad(m\ge3).
\]
Equivalently, its Coxeter diagram is edgeless or has at most two
vertices. If an irreducible component has rank at least three,
Smith form fails already over $\Z[q]_{(3,q-1)}$. If all components
have rank at most two, but the system is neither Boolean nor a
single irreducible dihedral system, Smith form fails over
$\Z[q]_{(p,q-1)}$ for any prime $p$ dividing a nontrivial dihedral
label $m$.
\end{theorem}

The theorem answers negatively the question in
\cite[Problem 5.1]{CCM} asking whether every hyperplane
arrangement has an integral Smith form. It also settles the
type-$A$ integral existence problem recorded in the introduction
of \cite[p.~188]{BJM}: the braid matrix on $n!$ chambers has an
integral Smith form precisely for $n\le3$. The positive dihedral
list is already \cite[Proposition 3.2]{CCM}; an elementary proof
is included to make the classification independent of external
matrix computations. The full rational braid Smith problem remains separate. See \cite[Section 7]{Stanley}. 

The main obstruction is an explicitly nonprincipal determinantal
ideal. For a matrix $A$, write $I_j(A)$ for the ideal generated
by its $j$-minors. A Smith form makes every such ideal principal.
The length function depends on the Coxeter system. The distinction matters even for isomorphic abstract groups.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \a/\i in {90/1,210/2,330/3}{\node[draw=deepsea,fill=mist,circle,inner sep=2pt] (v\i) at (\a:1) {$\i$};}
\draw[->,lagoon,thick] (v1)--(v2);\draw[->,lagoon,thick](v1)--(v3);\draw[->,lagoon,thick](v2)--(v3);
\node at (0,-1.1) {$m_X=3$};
\node at (3.8,.35) {$B_X=\begin{pmatrix}1&1&0\\-1&0&1\end{pmatrix}$};
\node at (3.8,-.70) {$B_XB_X^t=\begin{pmatrix}2&-1\\-1&2\end{pmatrix}$};
\draw[->,deepsea,thick](6.1,0)--(6.95,0);
\node[align=center] at (9.6,.10) {$A_3:\quad 3K_2\sqcup4K_3$\\[4pt]
$\begin{array}{r|rrr|r} & c_0&c_1&c_2&v(I_{15})\\\hline
\Q&1&6&11&22\\\mathbf F_3&1&6&7&23\end{array}$};
\end{tikzpicture}
\caption{One triple pencil loses one rank modulo three. The four losses in type $A_3$ put the fifteenth elementary divisor in degree three. The opposite flags of Lemma~\ref{flag} detect the next degree.}
\end{figure}

\section{Integral summands and localization}

\begin{lemma}[Exchange and local inheritance]\label{cx:inheritance}
Let $R$ be a commutative local domain. If square matrices $A,B$
have nonzero determinants and $A\oplus B$ has a Smith form over
$R$, then $A$ and $B$ have Smith forms over $R$.
\end{lemma}
\begin{proof}
We first recall a short module argument. If
$M=\bigoplus_{i=1}^tM_i$ and every $\End(M_i)$ is local, any
decomposition $M=N\oplus P$ partitions the displayed summands,
up to isomorphism. Induct on $t$. Let $i:M_1\to M$ and
$\pi:M\to M_1$ be the original inclusion and projection, and
let $e_N,e_P$ be the new projections. Since
\[
                    1=\pi e_Ni+\pi e_Pi,
\]
one term is a unit in the local ring $\End(M_1)$. Suppose it is
$a=\pi e_Ni$. The map $g=e_Nia^{-1}$ has image in $N$ and
$\pi g=1$. Its image is a graph over $M_1$, so
\[
 M=g(M_1)\oplus\bigoplus_{i>1}M_i,
 \qquad N=g(M_1)\oplus(N\cap\ker\pi).
\]
Quotienting by $g(M_1)$ reduces the assertion to $t-1$ summands.

Omit the unit entries of a Smith form for $A\oplus B$. Its
cokernel is a sum of $R/(d_i)$ with $d_i\mid d_{i+1}$ and every
$d_i$ a nonzero nonunit. The endomorphism ring $R/(d_i)$ is local.
Thus $\coker A$ and $\coker B$ are sums of complementary
subcollections of these cyclic modules. Each subcollection still
forms a divisibility chain.

To pass from modules to the original matrices, remove unit pivots
from $A$ until the remaining square matrix $A_0$ has all entries
in the maximal ideal $\mathfrak m$. Its size equals
\[
             \dim_{R/\mathfrak m}(\coker A_0/\mathfrak m\coker A_0),
\]
hence equals the number of its selected cyclic summands. Let $D$
be their diagonal presentation of this same size. Lift a cokernel
isomorphism to $U:R^s\to R^s$. Minimality makes $U$ invertible
modulo $\mathfrak m$, and hence invertible over $R$. It carries
$\im A_0$ onto $\im D$. Both matrices are injective, so their
columns are bases of these relation modules. Consequently
$UA_0=DV$ for an invertible $V$. Restoring the removed unit pivots
proves the assertion for $A$, and likewise for $B$.
\end{proof}

\begin{theorem}[Gated localization splitting]\label{cx:gate}
Let $F$ be a face of a real hyperplane arrangement $\A$, with
support flat $X$. Give its hyperplanes independent symmetric
weights $a_H$. Over $\Z[a_H:H\in\A]$, the chamber matrix of
$\A$ is equivalent by unitriangular operations to a direct sum
having the chamber matrix of
$\A_X=\{H:X\subseteq H\}$ as one summand. The same statement
holds for a finite loopless oriented matroid and the restriction
to the zero set of a covector. In particular,
\[
                  M_W(q)\sim M_{W_J}(q)\oplus K_J(q)
                         \quad\text{over }\Z[q]
\]
for every standard parabolic subgroup $W_J$.
\end{theorem}
\begin{proof}
Order the chambers incident with $F$ first. Their signs outside
$\A_X$ are the fixed signs of $F$, and their signs on $\A_X$
range over all chambers of that localization. For any chamber
$T$, its gate $g_F(T)$ retains the signs of $T$ on $\A_X$ and
the signs of $F$ elsewhere. This is an incident chamber. Perturb
a point of $F$ slightly toward a point of $T$. For any incident
chamber $C$,
\[
 \operatorname{Sep}(C,T)=\operatorname{Sep}(C,g_F(T))
                  \mathbin{\dot\cup}\operatorname{Sep}(g_F(T),T).
\]
The two sets use, respectively, hyperplanes in and outside $\A_X$.
Thus, if $A$ denotes the incident principal block, the full matrix
has the form
\[
 V=\begin{pmatrix}A&AC\\C^{\mathsf T}A&D\end{pmatrix},\qquad
 \begin{pmatrix}I&0\\-C^{\mathsf T}&I\end{pmatrix}
 V\begin{pmatrix}I&-C\\0&I\end{pmatrix}
       =A\oplus(D-C^{\mathsf T}AC).
\]
The column of $C$ indexed by $T$ has just one nonzero entry,
the monomial for $\operatorname{Sep}(g_F(T),T)$ in the row
indexed by $g_F(T)$. No division occurs.

For an oriented matroid the gate is the covector composition
$F\circ T$. It is a tope, and every restriction tope on $Z(F)$
is obtained this way: extend a covector representing that
restriction to a tope, then compose with $F$. The same separation
identity proves the assertion. For a Coxeter parabolic the identity
also follows directly from $v=x_vu_v$, with $x_v\in W_J$ and
$u_v$ its minimal coset representative:
$\ell(w^{-1}v)=\ell(w^{-1}x_v)+\ell(u_v)$ for $w\in W_J$.
\end{proof}

After equal-parameter specialization both blocks have nonzero
determinant, since the full matrix and $A$ equal the identity at
$q=0$. Lemma~\ref{cx:inheritance} therefore shows that every
local obstruction for a localization or parabolic propagates
to the full arrangement.

\section{The second Smith layer in odd characteristic}

Let $\A$ be a central real arrangement of $h$ distinct
hyperplanes, with $N$ chambers. For a rank-two flat $X$, put
$m_X=|\{H:X\subseteq H\}|$.

\begin{theorem}[Rank-two formula]\label{cx:second-layer}
Over $K[[q-1]]$, where $\operatorname{char}K\ne2$, let $c_j$
be the number of Smith exponents equal to $j$ for the
equal-parameter chamber matrix $M$. Then
\[
 c_0=1,\qquad c_1=h,\qquad
 c_2=\sum_{\rank X=2}
 \begin{cases}
 m_X-1,&m_X\ne0\text{ in }K,\\
 1,&m_X=0\text{ in }K.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Orient the hyperplanes and let $s_i(C)\in\{1,-1\}$ be their
sign functions. For $I\subseteq[h]$, let $v_I$ have entries
$\prod_{i\in I}s_i(C)$, and set $z=(1-q)/(1+q)$. This is a
uniformizer at $q=1$. The sign expansion is
\begin{equation}\label{cx:sign-expansion}
 M=\left(\frac{1+q}{2}\right)^h
                \sum_{I\subseteq[h]}z^{|I|}v_Iv_I^{\mathsf T}.
\end{equation}
The constant function and the $h$ single sign functions are
independent. Crossing a generic point of $H_i$ in any linear
relation isolates twice its coefficient. Choose constant
coordinates sending these columns to the first $h+1$ coordinate
vectors. Let $Q$ be the remaining rows of the matrix of pair
columns $v_{\{i,j\}}$.

The expansion has one unit pivot, $h$ pivots of order one, and
a residual block with leading coefficient $QQ^{\mathsf T}$ in
order two. Indeed, its cross blocks start in order two; clearing
the unit pivot changes the residual block only in order four,
and clearing the order-one block changes it only in order three.
Thus $c_2=\rank(QQ^{\mathsf T})$.

A coefficient vector $a=(a_{ij})$ lies in $\ker Q$ precisely when
$F(C)=\sum_{i<j}a_{ij}s_i(C)s_j(C)$ is a linear combination of
the constant and the single sign functions. Centrality makes
$F$ even under $C\mapsto-C$, so independence of the odd single
sign functions makes $F$ constant. Its jump across $H_i$ is
\[
                       2s_i\sum_{j\ne i}a_{ij}s_j.
\]
On $H_i$, group the restrictions of the other hyperplanes by
their common rank-two flat. Distinct restricted sign functions
are independent by the same wall-crossing argument.

For one flat $X$, orient its pencil of normals in a common open
half-plane and order their angles. The zero-jump equations are
\[
                 \sum_{j>i}a_{ij}-\sum_{j<i}a_{ji}=0.
\]
These are the incidence equations of $K_{m_X}$. Changing from
the original orientations merely changes signs of pair
coordinates. Every pair belongs to one flat, so these changes
are independent between flats and preserve the pair Gram form.
After these independent sign changes on the columns of $Q$, let $B=\bigoplus_X B_X$, where $B_X$ is an oriented incidence
matrix of $K_{m_X}$ with one row deleted. The preceding argument,
and connectivity of the chamber adjacency graph for the converse,
give $\ker Q=\ker B$.

Each $B_X$ is surjective over any field, since a spanning tree
has a unimodular reduced incidence matrix. Hence $Q=TB$ with
$T$ injective, and
\[
 \rank(QQ^{\mathsf T})=\rank(BB^{\mathsf T}),\qquad
 B_XB_X^{\mathsf T}=m_XI_{m_X-1}-J_{m_X-1}.
\]
The last matrix has determinant $m_X^{m_X-2}$ when $m_X\ne0$;
when $m_X=0$ it is $-J$ and has rank one. Summing gives the claim.
\end{proof}

This proof uses no integral basis theorem for the chamber-function
algebra. The relevant degeneration is the elementary loss of
rank of a complete-graph Laplacian.

\section{From a modular rank loss to a nonprincipal ideal}

\begin{lemma}[Arithmetic gap]\label{cx:gap}
Suppose $M\in\Z[q]^{N\times N}$ has determinant a product of
monic cyclotomic polynomials, up to sign. Fix an odd prime $p$
and a minor size $j$. Suppose the rational gcd of the $j$-minors
has $(q-1)$-order $a$ and has no factor $\Phi_{p^r}$ for $r\ge1$.
If every $j$-minor reduced modulo $p$ has $(q-1)$-order at least
$a+1$, then $I_j(M)\Z[q]_{(p,q-1)}$ is nonprincipal.
\end{lemma}
\begin{proof}
The integral gcd $g$ divides $\det M$ by Laplace expansion, so
it is primitive and cyclotomic. The only cyclotomic polynomials
vanishing at $q=1$ in characteristic $p$ are $q-1$ and the
$\Phi_{p^r}$. Thus the reduction of $g$ has order precisely $a$
at $q=1$. A principal ideal in the local UFD would be generated
by this gcd up to a unit. Expressing it as a combination of the
minors, and reducing modulo $p$, contradicts the asserted order
gap: every denominator outside $(p,q-1)$ stays a local unit.
\end{proof}

\begin{theorem}[A general second-layer obstruction]\label{cx:criterion}
For an odd prime $p$ and a central real arrangement define
\[
 b_2=\sum_{\rank X=2}(m_X-1),\qquad
 s_p=\sum_{\substack{\rank X=2\\p\mid m_X}}(m_X-2).
\]
If $s_p>0$, set $j=h+b_2-s_p+2$. If
\[
                        v_{\Phi_p}(\det M)\le N-j,
\]
then $I_j(M)$ is nonprincipal over $\Z[q]_{(p,q-1)}$.
\end{theorem}
\begin{proof}
Put $u=b_2-s_p$. The first three exponent counts in
characteristic zero are $(1,h,b_2)$ and in characteristic $p$
are $(1,h,u)$. The sum of the first $j=1+h+u+1$ rational
exponents is $a=h+2u+2$, whereas in characteristic $p$ it is at
least $a+1$. These sums are the orders of the corresponding
determinantal gcds over the two DVRs.

Varchenko's determinant formula \cite{Varchenko} is a product
of factors $1-q^{2m(Y)}$ with nonnegative multiplicities.
For odd $p$, the factors contributing to $\Phi_{p^r}$ form a
subset of those contributing to $\Phi_p$. Hence
$v_{\Phi_{p^r}}(\det M)\le N-j$ for every $r\ge1$. At an
irreducible factor $f$ the rational rank is at least
$N-v_f(\det M)$, since each positive Smith exponent contributes
at least one to the determinant valuation. Thus each such rank
is at least $j$, excluding $\Phi_{p^r}$ from the gcd of the
$j$-minors. Apply Lemma~\ref{cx:gap}.
\end{proof}

\begin{corollary}[Essential real arrangements of rank three]
\label{cx:rank-three-general}
Suppose an odd prime $p$ divides some rank-two multiplicity of
an essential central real arrangement of rank three. The ideal
$I_{h+b_2-s_p+2}(M)$ is nonprincipal at $(p,q-1)$ if either
$p\nmid h$, or $p\mid h$ and $s_p\le h-3$.
\end{corollary}
\begin{proof}
The characteristic polynomial is
$t^3-ht^2+b_2t-(b_2-h+1)$. The chamber formula and the beta
invariant at the origin give
\[
 N=2b_2+2,\qquad \beta=b_2-2h+3.
\]
Each rank-two flat contributes
$(1-q^{2m_X})^{2(m_X-2)}$ to the Varchenko determinant, and the
origin contributes $(1-q^{2h})^\beta$. Therefore
\[
 v_{\Phi_p}(\det M)=2s_p+\beta\,\mathbf1_{p\mid h}.
\]
The criterion is $b_2-h-s_p-\beta\mathbf1_{p\mid h}\ge0$,
which is $s_p\le h-3$ when $p\mid h$.

If $p\nmid h$, let $A$ be the real incidence matrix of
hyperplanes against rank-two flats. Every pair of hyperplanes
has one such intersection, so
\[
 AA^{\mathsf T}=J+\diag(r_1-1,\ldots,r_h-1),
\]
where $r_i$ counts flats in the $i$th hyperplane. Essentiality
implies $r_i\ge2$; otherwise every hyperplane contains the same
line. The displayed matrix is positive definite. Consequently
the number of rank-two flats is at least $h$, and
\[
 b_2-s_p=\sum_{p\nmid m_X}(m_X-1)+\sum_{p\mid m_X}1\ge h.
\]
This proves the remaining case. The characteristic-polynomial
and chamber identities used here are the standard arrangement
identities, as presented for example in \cite{AM}.
\end{proof}

\section{Integral coordinates and opposite flags}
Orient the coordinates and put $h_i(C)=\mathbf1_{C_i=+}$,
$h_J=\prod_{i\in J}h_i$. Use the no-broken-circuit sets for a fixed
order of the ground set. We recall the integral straightening because
at two the sign characters do not form an integral coordinate change.

\begin{lemma}\label{nbc}
The evaluation columns $h_J$ indexed by the no-broken-circuit sets
form a unimodular basis of the tope lattice. Straightening a monomial
does not increase degree. In degree $j$, dependent $j$-sets contribute
zero modulo lower degrees, and independent $j$-sets straighten there
within their own flat.
\end{lemma}
\begin{proof}
For a signed circuit $C$, choose $y_i=h_i$ or $1-h_i$ according
to its sign. Both $\prod_{i\in C}y_i$ and $\prod_{i\in C}(1-y_i)$
vanish by circuit orthogonality. The first relation eliminates
a dependent support. Cancelling the highest term between the two
eliminates $C\setminus\{\min C\}$ with coefficient $\pm1$.
All terms of unchanged degree replace a larger element by $\min C$
and preserve closure. Multiplication by the other variables and
idempotence preserve termination in degree and then lexicographic
order. All tope indicators are integral polynomials in the $h_i$.
The no-broken-circuit theorem and the tope count give
$\sum b_i$ columns for that many topes \cite{OM,AM}, proving the claim.
\end{proof}

Let $B$ be this basis in increasing degree and $c_J=B^{-1}h_J$.
For independent parameters $t_i$ use the matrix
\[
 W_{CD}=\prod_{i:\ h_i(C)=h_i(D)=1}t_i,\qquad
 B^{-1}WB^{-\mathsf T}=\sum_J\prod_{i\in J}(t_i-1)c_Jc_J^{\mathsf T}.
\]
At $t_i=q_i^{-2}$ it is the independent-weight chamber matrix
multiplied on both sides by $\diag(\prod_{i:h_i(C)=1}q_i^{-1})$.
Set $t_i=1+x a_i$ with $a_1=1$. In blocks of degrees $i,j$ the
transformed matrix is divisible by $x^{\max(i,j)}$.
Write $G_j(\boldsymbol a)$ for the coefficient of $x^j$ in block
$(j,j)$. It is the Gram sum of degree-$j$ columns with weights
$\prod_{i\in J}a_i$. By Lemma~\ref{nbc} this is the direct sum of
the top forms of the rank-$j$ flat restrictions. Indeed the
straightening at that degree only uses circuits in the closure,
and the induced no-broken-circuit bases there are the same.
At $\boldsymbol a=\mathbf1$ abbreviate it to $G_j$.

\begin{lemma}[Opposite flags]\label{flag}
For each $1\le j\le r$ there are two integral tope functionals
annihilating all lower degrees whose pairing through $G_j$ is $\pm1$.
\end{lemma}
\begin{proof}
Let $i_1,\ldots,i_j$ be independent, and $X_l$ the closure of
the first $l$ labels. Choose covectors $F_l$ with zero set $X_l$,
including a tope $F_0$. Compose in decreasing order
\[
 F_j\circ (\epsilon_j F_{j-1})\circ\cdots\circ(\epsilon_1 F_0),
 \qquad \epsilon_i\in\{1,-1\}.
\]
Composition takes the first nonzero sign. The product-sign weighted
sum of evaluations on the resulting topes takes one difference on
each layer $X_l\setminus X_{l-1}$. Its value on a degree-$j$
monomial is $\pm1$ for a transversal of the layers and zero otherwise.
It kills lower degrees. Reverse the independent list for the second
functional. A layer $l$ of the first flag meets a layer $m$ of the
second only if $l+m\ge j+1$. Indeed the closures of disjoint parts
of an independent set intersect in rank zero by submodularity.
Summing over a common transversal forces equality throughout.
At equality the two prefixes intersect in a single basis element
and their closures intersect in rank one. Simplicity makes that
element the entire intersection. Thus the only common transversal
is the original set of $j$ labels. Its contribution is a unit.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=.73cm,font=\small]
\foreach \i in {1,...,4}{
 \node at (\i,0){$\i$};\node at (0,-\i){$\i$};
 \foreach \j in {1,...,4}{
 \pgfmathtruncatemacro{\k}{\i+\j}
 \ifnum\k<5\fill[mist] (\i-.47,-\j-.46) rectangle (\i+.47,-\j+.46);
 \node[gray] at (\i,-\j){$\varnothing$};\fi
 \ifnum\k=5\draw[draw=lagoon,fill=lagoon!12] (\i-.47,-\j-.46) rectangle (\i+.47,-\j+.46);
 \node at (\i,-\j){$i_{\j}$};\fi
 \ifnum\k>5\node[gray] at (\i,-\j){$*$};\fi}}
\node[align=left,anchor=west] at (5,-2.5)
{Row $l$: forward layer\\Column $m$: reverse layer\\[4pt]
$l+m\ge5$ on the support\\[3pt]
$\sum (l+m)=20$ on a transversal};
\end{tikzpicture}
\caption{The only shared transversal uses the four highlighted entries.
The stars can contain other elements but cannot occur in a common
transversal. No reduction modulo a prime changes the pairing.}
\end{figure}

\section{The top form and the first failed ideal}
Work in
\[
 A=\Z[x,a_2^{\pm1},\ldots,a_h^{\pm1},(1+xa_i)^{-1}:1\le i\le h],
 \qquad P_X=\frac{\prod_{i\in X}(1+xa_i)-1}{x}.
\]
By the oriented-matroid determinant theorem
\cite[Corollary~5.7]{HW}, up to a unit,
\begin{equation}\label{dense}
 \det W=x^{\sum_j jb_j}\prod_{X\ne\varnothing}
 P_X^{\beta_X n_X},\qquad n_X=\#\{\text{topes of }\mathcal M/X\}.
\end{equation}
The exponent of $x$ also follows by factoring $x^j$ from degree-$j$
rows. The resulting block lower triangular reduction has invertible
diagonal blocks over $\Q$ at unit slopes, since the Gram sums include
the basis columns. For the ground set write $P=P_{[h]}$.

\begin{lemma}\label{top}
Suppose no proper connected flat has size divisible by $p$.
Over the localization of $A$ at $(p,x,a_i-1:i>1)$ the matrix $W$
is equivalent to the diagonal in Theorem~\ref{cx:localideal} with
$E,T_h$ replaced by $x,P$. Over $\Z_{(p)}$ the top form $G_r$ has
$\beta$ entries $h$ and $b_r-\beta$ unit entries up to equivalence.
\end{lemma}
\begin{proof}
In every proper flat restriction all factors $P_X$ with positive
exponent are units. Formula~\eqref{dense} and division of its graded
rows show that every lower $G_j(\boldsymbol a)$ is invertible in the
local ring. Eliminate these lower blocks successively. A cleared block
of degree $i$ alters a later diagonal block $j$ only in order
$2j-i>j$. We reach $x^r K$ at the top, with
$K\bmod x=G_r(\boldsymbol a)$ and $\det K$ a unit times $P^\beta$.

We show $PK^{-1}$ is integral in this ring. For a covector $F\ne0$
let $K_F$ be the chamber matrix on its star, a copy of the restriction
to its zero flat, with coordinate embedding $L_F$. In the original
independent weights put $Q=\prod q_i$, let $J$ interchange opposite
topes and $b=(-1)^{r-1}$. Then
\[
 V\sum_{F\ne0}(-1)^{\rank z(F)} L_F K_F^{-1}L_F^{\mathsf T}=bI+QJ .
\]
Here $z(F)$ denotes the zero flat. Indeed the gate in
Theorem~\ref{cx:gate} leaves the entry $V_{CD}$ precisely for faces
$0<F\le D$ with $z(F)\cap\operatorname{Sep}(C,D)=\varnothing$.
For $C\ne\pm D$ the proper part of this filter is contractible
by \cite[Lemma~2.5]{HW} with reference tope $-C$. The intervals are
Eulerian, so grouping chains by their least face makes the signed sum
zero after including $D$. For $C=D$ the proper interval is a sphere
of dimension $r-2$, giving $b$, and for $C=-D$ only $D$ remains.
Multiplication by $bI-QJ$ proves the inverse identity.

Here the local order calculation uses the ranks of zero flats. Each proper star of rank $i$ has $x^i K_F^{-1}$ integral by the same
lower-block elimination. As $1-Q^2$ is associated to $xP$, we obtain
$x^r P W^{-1}$ integral. Adjoining the units $q_i$ with
$q_i^2=t_i^{-1}$ is finite free and faithfully flat, even at two, so
the calculation descends. This proves the assertion about $K^{-1}$.

If $P$ is a unit we are done. Otherwise $P$ is part of a regular
parameter system. In fact for $h>1$ its coefficient of $a_h$ is a
unit, and the quotient eliminates $a_h$. If $h=1$ then $P=1$.
Remove unit pivots from $K$, leaving a square block $D$ of size $s$
in the maximal ideal. The determinant implies $s\le\beta$ by
maximal-ideal order. Integrality of $PD^{-1}$ gives $s\ge\beta$ by
its determinant. Thus $PD^{-1}$ is invertible and $D\sim PI_\beta$.
Specializing the slopes to one and $x$ to zero proves the claim about
$G_r$. Taking $x=q^{-2}-1$ instead proves the unobstructed endpoint
list, since $x$ is associated to $E$ and $P$ to $T_h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cx:localideal} in the obstructed case]
Use $a_i=1$ and $x=q^{-2}-1$. At the least bad rank $k$ the preceding
argument splits off $E^i I_{b_i}$ for $i<k$. By Lemma~\ref{top}
applied to each rank-$k$ restriction, $G_k$ has $u$ unit pivots,
and the remaining elementary divisors are $|X|$ repeated $\beta_X$
times for $X\in\mathcal D$. After removing the common $x^k$ in the
remaining block, split off these $u$ unit pivots. What remains is
a matrix $D$ with entry ideal reducing to $(p^e)$ modulo $(x)$.
Indeed the degree-$k$ block reduces to $G_k$ and all higher rows
and columns vanish there. This assertion is over $R/(x)$, which
need not be reduced after further reduction modulo $p$.

The degree-$(k+1)$ diagonal block in $D$ is
$x G_{k+1}+O(x^2)$. Clearing the $u$ unit pivots changes it only
in order two, since both cross blocks are divisible by $x$.
Lemma~\ref{flag} gives an entry combination equal to $x$ times
a unit. Thus $I_1(D)=(p^e,x)$ in $R$. Restoring the powers and
pivots gives \eqref{eq:ideal}: the first $j-1$ diagonal entries
divide all subsequent entries, and at the next step the ideal is
their product times $x^k I_1(D)$. The local UFD has no common
nonunit divisor of $p$ and $E$, whereas the ideal is proper.
This proves nonprincipality and every earlier ideal assertion.
\end{proof}

\subsection{Unequal lengths and specialized Smith exponents}
\begin{theorem}\label{weighted}
Assign each element a positive integer length $s_i$ prime to $p$. Put $s(X)=\sum_{i\in X}s_i$ and take $V_{CD}=q^{s(\operatorname{Sep}(C,D))}$. Theorem~\ref{cx:localideal} holds at both endpoints with $T_h$ replaced by $T_{s([h])}$ and with $s(X)$ in place of $|X|$ in both the divisibility tests and $e$. The Whitney numbers and beta invariants are unchanged.
\end{theorem}
\begin{proof}
Set $x=q^{-2s_1}-1$, a unit times $E$ in $R$. The ratios $a_i=(q^{-2s_i}-1)/x$ are local units congruent to $s_i/s_1$ modulo $E$ by geometric summation. Thus $P_X$ specializes to a unit times $T_{s(X)}$ and reduces to $s(X)/s_1$ modulo $E$.

Here is why the preceding proof works at these slopes. In the universal ring use the maximal ideal with $x=0$ and $a_i=s_i/s_1$ in $\F_p$. The proof of Lemma~\ref{top} used the values of the slopes only to invert the proper connected factors and to eliminate $a_h$ in the remaining divisor. The latter coefficient is still a unit. Hence on each unobstructed restriction the same diagonal holds before specialization. Setting $x=0$, $a_i=s_i/s_1$ over $\Z_{(p)}$ gives the top Gram entries, up to units, equal to one or $s(X)$ with the multiplicities of that lemma. For a restriction reindex its first element and rescale $x$ by the corresponding unit. In Lemma~\ref{flag} the unique common transversal now contributes the product of its slopes up to sign, still a unit. Thus the degree-$(k+1)$ argument obtains $E$ in the remaining entry ideal while reduction modulo $E$ gives $(p^e)$. This proves every assertion.
\end{proof}

\begin{corollary}\label{special}
Let $q_0$ be an integer with $q_0\equiv\epsilon\bmod p$ and $|q_0|>1$. Put $v=v_p(1-q_0^2)$. In the obstructed case of Theorem~\ref{weighted}, the first $j-1$ Smith exponents of $V(q_0)$ over $\Z_{(p)}$ are $iv$ repeated $b_i$ times for $i<k$ and $kv$ repeated $u$ times. The next exponent is
\[
                     kv+\min(e,v).
\]
In the unobstructed case specialize the full diagonal and take valuations.
\end{corollary}
\begin{proof}
Evaluation is local and commutes with taking minor ideals. The asserted exponent is the difference of the valuations at sizes $j$ and $j-1$.
\end{proof}

\subsection{The endpoint test for arbitrary lengths}\label{mixed}
A singleton factor and a product of two factors can be incomparable
in the local ring even though they become comparable over every
discrete valuation ring. This already happens on three independent
labels.

For uniform matroids the earlier calculation \cite{unequal} gives
the full diagonal on an ordered monomial chart and all Smith orders over a discrete valuation ring. The chart diagonal need not be ordered by divisibility. Here we work in the endpoint local ring of $\Z[q]$ and allow all simple oriented matroids.

For a nonempty label set order the labels by $a_i=v_p(s_i)$ with $a_1\le\cdots\le a_h$ and put
$x_i=q^{-2p^{a_i}}-1$. These form a divisibility chain in $R$ and
$q^{-2s_i}-1$ is associated to $x_i$. For a list of factors let $\Pi$
be their product. The next ideal means the minor ideal of size one
more than the length of the list. Earlier ideals are generated by
the initial products.

\begin{theorem}[Arbitrary positive integral lengths]\label{arb}
When all $a_i$ agree, apply Theorem~\ref{weighted} with lengths
$s_i/p^{a_1}$ and parameter $q^{p^{a_1}}$. Otherwise there are two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a_h>a_2$, let $u=\max\{i:a_i=a_2\}$. After
$1,x_1,\ldots,x_u$ the next ideal is $\Pi\,(x_{u+1},x_1x_2)$.
It is nonprincipal.
\item Suppose $a_1<a_2=\cdots=a_h$. Put $x=x_1$, $y=x_2$.
Call a connected flat $X$ avoiding label $1$ exceptional when
$p$ divides $m_X=\sum_{i\in X}s_i/p^{a_2}$. Start with one copy of
$1$. For each $1\le j\le r$ in order append
\[
    xy^{j-1}\ [b_j^+],\qquad y^j\ [b_j^-],\qquad
    b_j^+=\sum_{\substack{\rank X=j\\1\in X}}|\mu(\varnothing,X)|,
    \quad b_j^-=b_j-b_j^+ .
\]
If there is no exceptional flat, this is the Smith form.
Otherwise let $k$ be their least rank, $\mathcal D$ those of rank $k$
and $e=\min_{X\in\mathcal D}v_p(m_X)$. Stop at degree $k$,
retaining all its first group and only $b_k^--\sum_{X\in\mathcal D}
\beta_X$ copies in its second group. The next ideal is
$\Pi\, y^k(p^e,x)$. It is nonprincipal.
\end{enumerate}
\end{theorem}

\begin{proof}
In the common-valuation case substitution is local at the corresponding
endpoint. The ideal calculation survives since $p$ and
$1-q^{2p^{a_1}}$ have no common prime divisor. Otherwise use the
basis of Lemma~\ref{nbc}, with label $1$ first. Each term in the Gram
expansion has coefficient $\prod_{i\in J}(q^{-2s_i}-1)$.

\smallskip\noindent\emph{The first two valuations.}
In (i) the constant and singleton terms are diagonal with entries
$1$ and unit multiples of $x_i$. Every other term is divisible by
$x_1x_2$. Clear the constant and the first $u$ singletons, with
unit quotients at each step. The residual entry ideal is contained in
$(x_{u+1},x_1x_2)$. The opposite flags on the independent labels $1,2$
annihilate the constant and all singletons. Their pairing in degree
two is a unit times $x_1x_2$, by the unique transversal. Every higher
term has an extra factor in the maximal ideal. The corrections from
clearing the pivots have such a factor too, since both cross terms
start at $x_1x_2$ and each pivot divides $x_2$. Thus the entry ideal
contains $x_1x_2$ and the singleton at $u+1$ gives $x_{u+1}$. After
division by $x_2$ the two generators are nonunits without a common
prime divisor. Indeed $x_{u+1}/x_2$ is a geometric sum taking a nonzero
integer value at every complex root of $x_1$ and is primitive up to a
Laurent monomial.

\smallskip\noindent\emph{One smaller valuation.}
In (ii) $y/x$ is a nonunit of $R$. A no-broken-circuit set spanning a
flat containing $1$ must contain $1$, since otherwise adjoining $1$
exhibits a broken circuit in the set. Call the two groups at degree $j$
the plus and minus groups with factors $xy^{j-1}$ and $y^j$. A
degree-$j$ column contributes at its own flat in that degree.
A higher column has weight divisible by $xy^j$. Thus each row and
column is divisible by its indicated factor, including the minus
group.

In any flat restriction containing $1$, the number of plus rows is
$\sum_{X\ni1}\beta_X n_X$, where flats and contractions are taken
inside the restriction. To see this, put $t_1=1+t$ and $t_i=1+t^2$
for $i>1$ in the independent determinant formula. A flat containing
$1$ contributes order one per factor and every other flat contributes
two. On the matrix side the order is the sum of $2j-1$ over plus
rows and $2j$ over minus rows. Indeed after row division the leading
diagonal blocks are positive definite Gram sums over $\Q$, each
containing its basis columns, and the blocks above them vanish
modulo $t$. Comparing with twice the order at equal slopes proves
the identity.

Consequently the determinant after division by the row factors is a
unit if the restriction has no exceptional flat. A factor on a flat
containing $1$ is associated to $x$, since its length sum has valuation
$a_1$. On a connected flat avoiding $1$ the factor is associated to $y$
unless the flat is exceptional. The test for restrictions avoiding $1$
follows directly from \eqref{dense}. Modulo the maximal ideal the
row-divided matrix is block lower triangular with diagonal blocks
separated by flat. Each block agrees with the top block in the
restriction to that flat. Thus all blocks before the first exceptional
rank have invertible leading matrices. They can be cleared in the
given order, since later factors are multiples of earlier ones.
This proves the whole list when there is no exception.

At rank $k$ every plus flat has no exceptional subflat. Clear its
block as well. The degree-$k$ minus block divided by $y^k$ reduces
modulo $x$ to the sum of top forms on the flats avoiding $1$, with
slopes $s_i/p^{a_2}$. Indeed higher columns contribute multiples of
$xy^k$. Clearing smaller degrees changes this block by multiples of
$y^{2k}/y^{k-1}=y^{k+1}$, and the cross block with the plus group
in the same degree starts at $xy^k$ because the flats differ.
On each minus flat Lemma~\ref{top} with the slopes of
Theorem~\ref{weighted} gives the stated unit count and the remaining
entries $m_X$ up to units. Splitting the unit pivots in the divided
matrix therefore leaves the entry ideal $(p^e)$ modulo $x$.

Finally $k<r$. In degree $k+1$ take opposite flags on a basis of an
exceptional flat together with $1$. In the divided matrix the pairing
is $x$ times a unit. The chosen transversal contributes precisely
that order, and higher terms have a further factor in the maximal
ideal. Corrections from cleared groups have a factor $x^2$ after
division, since the original cross terms are multiples of $xy^k$
and all removed pivots divide $y^k$. This gives $(p^e,x)$.
Its generators have no common nonunit divisor and it is proper.
Restoring the factors proves the ideal formula.
\end{proof}

\begin{corollary}\label{mixedinteger}
Use $q_0$ and $v$ as in Corollary~\ref{special}. In the failing cases of Theorem~\ref{arb} the next integer Smith entry after the indicated initial list has $p$-adic order
\[
 \begin{cases}
 \min\{v+a_{u+1},2v+a_1+a_2\},&\textup{(i)},\\
 k(v+a_2)+\min\{e,v+a_1\},&\textup{(ii)}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Specialization into $\Z_{(p)}$ takes $x_i$ to an element of order $v+a_i$. Indeed when a unit congruent to one is raised to the $p$th power its difference from one gains one order by the binomial expansion, provided at $p=2$ the initial order is at least two. Here $q_0^2\equiv1\bmod 8$ for odd $q_0$. Take the smaller order of the two ideal generators and subtract the order of the preceding minor ideal.
\end{proof}

The Boolean arrangement on three labels with lengths $(1,1,p)$
already fails in (i), at the fourth minor ideal. With lengths
$(1,p,p)$ it has a Smith form at both endpoints by (ii). For a pencil
of $p$ lines with $p$ odd and one independent label, assign length $p$
on the pencil and length one on the independent label. The pencil is
exceptional in (ii), although the singleton factors fit into the list.

\section{The integral lift in the uniform case}
\begin{theorem}\label{lift}
The uniform list in Theorem~\ref{global} is a matrix equivalence
in the original size over $R=\Z[q]$.
\end{theorem}
\begin{proof}
The Boolean case follows by tensoring the two-by-two equivalence.
Rank two is Proposition~\ref{cx:dihedral}, since simple rank-two
oriented matroids have cyclic chamber order. Assume $3\le r<h$,
put $T=T_h$ and $S=R/(T)$. In particular $q$ is a unit on $S$.

\paragraph{The free quotient.}
In the universal ring $A$, divide the rows of $B^{-1}WB^{-\mathsf T}$
of degree $i$ by $x^i$, obtaining $H$. For uniform matroids the
only nonempty connected flats are singletons and the ground set.
Thus $\det H$ is a unit times $P^\beta$. Moreover $PH^{-1}$ is
integral. In the face identity all proper stars are Boolean,
so their inverse denominators divide $x^{r-1}$ up to units.
It follows that $x^r PH^{-1}$ is integral. Since $P$ and $x$ are
coprime in the UFD and the determinant bounds all denominators,
the asserted cancellation follows.
At each prime over $P$, the regular-parameter argument of
Lemma~\ref{top} makes $\coker H$ free of rank $\beta$ over the
local divisor. Thus it is projective over $A/(P)$, a localization
of a polynomial ring over $\Z$ by eliminating $a_h$.

For clarity, a finite projective over such a localization is stably
free. Clear denominators in a presentation and use a finite projective
resolution over the regular polynomial ring. Localization gives a
split resolution of the projective, and homotopy invariance of $K_0$
over $\Z$ gives its class equal to its rank. Equality in $K_0$
implies stable freeness by adding a projective complement.
Specialize $a_i=1$ and $x=q^{-2}-1$ over $R[q^{-1}]$.
The resulting cokernel is stably free over $S$, hence free by Bass
cancellation when $\beta=\binom{h-2}{r-1}>1$, since $S$ has
dimension one. For rank one use the determinant instead.
See \cite[Chapters I--II]{Weibel}.

\paragraph{Restoring polynomial row operations.}
Let $D=\diag(E^{|J|})$ in the chosen basis. Over $R[q^{-1}]$
the preceding gauge gives $U V=D H'$, where
$U=B^{-1}\diag(q^{-|C^+|})$ with $|C^+|$ the number of positive
signs in $C$. The matrix $H'$ differs from the specialized $H$
by invertible changes, since $x/E=q^{-2}$.
Over $R/(E^r)$ choose a diagonal unit matrix $L$ with
$\det(LU)=1$. Then $LU$ lifts to a unimodular matrix $U_0$ over
$R$. Indeed $B^{-1}$ is a product of elementary and diagonal
unit matrices over $\Z$. Move all diagonal factors to one end
and express the resulting determinant-one diagonal as products
of elementary two-by-two operations. Lift each coefficient.
Consequently $U_0 V=D H_0$ for a polynomial matrix $H_0$, by row
divisibility modulo $E^r$. Its determinant is associated to $T^\beta$
by the chamber determinant formula.

Over $R[q^{-1}]$ the matrix $D^{-1}U_0U^{-1}D$ is invertible.
Its entries are integral there because $U_0U^{-1}\equiv L$ modulo
$E^r$, and its determinant is a unit. Hence $\coker H_0$ becomes
$S^\beta$ after inverting $q$. Already $q$ acts invertibly since
$T^\beta$ annihilates this module. Write
$\pi:R^N\to S^\beta$ for the quotient with kernel $\im H_0$.

\paragraph{Respecting the lower layers.}
The $t=b_r=\binom{h-1}{r-1}$ top generators of $\pi$ generate
modulo $E$. Indeed the row-divided matrix $H$ modulo $x$ is block
lower triangular with identity blocks below degree $r$ at unit
slopes. The preceding change $D^{-1}U_0U^{-1}D$ preserves the
top coordinate space modulo $E$ and is invertible on it.
Thus the top generators together with $E^r$ times all lower ones
generate over $S$, by checking at each maximal ideal.

The following column changes on $\pi$ are permitted: elementary
changes within the top, addition of a top column to a lower one
with arbitrary coefficient, and addition of $E^r$ times a lower
column to a top one. Indeed each lifts to an elementary matrix $C$
over $R$ with $D C D^{-1}$ invertible over $R$.
Project to one target coordinate. Its top entries together with
the scaled lower entries form a unimodular row. Since $S$ has
stable rank at most two \cite[Chapter I]{Weibel} and
$t-\beta=\binom{h-2}{r-2}\ge2$, one can make the top entries alone
unimodular by adding multiples of the scaled lower entries.
To see this, shorten the row one lower entry at a time by the stable
range condition. The changes to the remaining lower entries can be
kept as formal linear combinations of the original scaled entries.
The prescribed changes to the top are consequently permitted.

Elementary top operations make this coordinate $(1,0,\ldots,0)$
on the top: shorten to a unimodular row with one spare position,
make that position one and clear the others. Clear the lower entries
in this coordinate by the chosen top pivot. Changing the target basis
makes that pivot a coordinate vector. The other top columns and the
scaled lower columns now generate the remaining summand. Repeat,
keeping two spare top positions throughout. We have reduced $\pi$
to the coordinate quotient on $\beta$ top positions. Its kernel
is diagonal with $T$ in those positions and ones elsewhere.
If the combined lifted change is $C$, then
$D C^{-1}H_0=(D C^{-1}D^{-1})U_0V$. The columns of $C^{-1}H_0$
and of the kernel diagonal are two bases of the same free submodule,
so a right basis change finishes the asserted equivalence.
\end{proof}

\section{The three irreducible rank-three reflection systems}

\begin{theorem}\label{cx:rank-three}
The ideals $I_{15}(M_{A_3})$, $I_{30}(M_{B_3})$, and
$I_{66}(M_{H_3})$ are nonprincipal over $\Z[q]_{(3,q-1)}$.
\end{theorem}

The incidence data needed for the proof are
\[
\begin{array}{c|rr|rrrr|rr}
W&h&|W|&\#m_X=2&\#m_X=3&\#m_X=4&\#m_X=5&b_2&s_3\\\hline
A_3&6&24&3&4&0&0&11&4\\
B_3&9&48&6&4&3&0&23&4\\
H_3&15&120&15&10&0&6&59&10
\end{array}
\]
In all three cases $p=3$ divides $h$, and $e=1$.
Formula~\eqref{eq:ideal} gives the displayed ideals with exponents
$22,49,115$, respectively. We give the independent cyclotomic proof as
well, since it determines the cube-root rank.

These counts need no flat enumeration. A fundamental spherical
Coxeter triangle has vertex labels $(2,3,3)$, $(2,3,4)$, or
$(2,3,5)$. A vertex of label $r$ lies in $2r$ triangles. Each
occurrence of that label therefore gives $|W|/(2r)$ rays, or
$|W|/(4r)$ unoriented intersection lines. This gives the table;
$h=6,9,15$ also follows from
$\sum_X\binom{m_X}{2}=\binom h2$.

Corollary~\ref{cx:rank-three-general} proves the assertions for
$B_3$ and $H_3$, since $4\le9-3$ and $10\le15-3$.
For $A_3$, the second-layer counts are $(1,6,11)$ over $\Q$
and $(1,6,7)$ over $\F_3$. Thus the rational order of the
$15$-minor gcd is $22$, while every reduced $15$-minor has
order at least $23$. It remains to exclude a collapsing
nonendpoint cyclotomic factor.

\begin{lemma}[The cube-root rank from small Fourier blocks]
\label{cx:fourier}
If $\zeta^2+\zeta+1=0$, then
$\rank_{\Q(\zeta)}M_{A_3}(\zeta)=17$.
\end{lemma}
\begin{proof}
The matrix is regular multiplication, up to a harmless transpose
or inversion of group indices, by
$\Theta=\sum_{w\in S_4}\zeta^{\operatorname{inv}(w)}w$.
Use the five usual irreducible representations of $S_4$:
the trivial and sign representations, the standard representation
$W$, its sign twist, and the two-dimensional representation $U$.
For $W$ use the basis $e_1-e_4,e_2-e_4,e_3-e_4$ in the
permutation representation. For $U$ use the standard quotient
of the action on the three perfect matchings
$12|34,13|24,14|23$, in the basis $e_1-e_3,e_2-e_3$.
Direct summation of the 24 permutations, reducing by
$\zeta^2=-1-\zeta$, gives
\[
\begin{aligned}
 \Theta_{\mathrm{triv}}&=0,&\Theta_{\sgn}&=-6,\\
 \Theta_W&=(1+2\zeta)
 \begin{pmatrix}0&0&0\\0&1&-1\\0&-1&1\end{pmatrix},&
 \Theta_U&=\begin{pmatrix}-3&-3\\3&9\end{pmatrix},
\end{aligned}
\]
and
\[
 \Theta_{\sgn\otimes W}=
 \begin{pmatrix}
 -4-8\zeta&-6-6\zeta&-4-2\zeta\\
 -2-4\zeta&3&1-4\zeta\\
 2+4\zeta&3&5+4\zeta
 \end{pmatrix}.
\]
The last two full-rank determinants are $-18$ and $216$.
The standard block has rank one. The irreducibles occur in the
regular representation with multiplicities $1,1,3,2,3$,
respectively; their squared dimensions sum to $24$. The regular
rank is therefore
\[
                      0+1+3\cdot1+2\cdot2+3\cdot3=17.
\]
The displayed block definitions and sums also provide a small
certificate independent of a chosen large minor.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{cx:rank-three}]
For $A_3$ the determinant is
\[
              (1-q^2)^{36}(1-q^6)^8(1-q^{12})^2.
\]
At $(3,q-1)$ its only possible nonunit irreducible factors are
$q-1$ and $\Phi_3$. Lemma~\ref{cx:fourier} excludes $\Phi_3$
from the $15$-minor gcd, because the rank there is $17$.
The order gap $22<23$ and Lemma~\ref{cx:gap} finish the proof.
\end{proof}

\section{The positive cases and the reducible obstruction}

Recall $E=1-q^2$ and $T_m=1+q^2+\cdots+q^{2m-2}$.

\begin{proposition}[The dihedral list, cf.\ \cite{CCM}]
\label{cx:dihedral}
For $m\ge2$, the integral Smith form of $M_{I_2(m)}$ is
\[
                 1,\qquad E^{[m]},\qquad E^2,\qquad
                 (E^2T_m)^{[m-2]},
\]
where brackets denote multiplicity. The rank-one form is
$\diag(1,E)$.
\end{proposition}
\begin{proof}
Index the $2m$ chambers cyclically by $0,\ldots,2m-1$, so
\[
                   V_{ij}=q^{\min(|i-j|,2m-|i-j|)}.
\]
Let $P$ be unit
lower bidiagonal with $P_{i,i-1}=-q$. In the order
$0,A,m,B$, where $A=(1,\ldots,m-1)$ and
$B=(m+1,\ldots,2m-1)$, direct subtraction gives
\[
 PVP^{\mathsf T}=
 \begin{pmatrix}
 1&0&0&Ev^{\mathsf T}\\
 0&EI&0&-Eq^mI\\
 0&0&E&0\\
 Ev&-Eq^mI&0&EI
 \end{pmatrix},\qquad v=(q^{m-1},q^{m-2},\ldots,q)^{\mathsf T}.
\]
Clear the first pivot, and then the off-diagonal $A,B$ blocks
with multipliers $q^m$. All operations are integral. The result is
\[
               1\oplus EI_m\oplus E^2L,
               \qquad L=T_mI_{m-1}-vv^{\mathsf T}.
\]
Reverse the last coordinates, so $v=(q,q^2,\ldots,q^{m-1})^{\mathsf T}$.
Let $U$ have diagonal one and first-column entries
$U_{i1}=-q^{i-1}$ for $i>1$, with all other off-diagonal entries
zero. Then $Uv=qe_1$ and $v^{\mathsf T}U^{-1}e_1=(T_m-1)/q$;
the latter notation is a polynomial identity. Hence
\[
 ULU^{-1}=
 \begin{pmatrix}
 1&-q^3&-q^4&\cdots&-q^m\\
 0&T_m&0&\cdots&0\\
 \vdots&0&T_m&\ddots&\vdots\\
 0&\cdots&0&\cdots&T_m
 \end{pmatrix}.
\]
Clear the first row. For $m=2$ this block is just $(1)$.
The resulting list is already a divisibility chain. The rank-one
calculation is the single unit pivot in
$\left(\begin{smallmatrix}1&q\\q&1\end{smallmatrix}\right)$.
\end{proof}

\begin{proposition}\label{cx:product}
For $m\ge3$ and every prime $p\mid m$, the chamber matrix of
$A_1\times I_2(m)$ has no Smith form over $\Z[q]_{(p,q-1)}$.
\end{proposition}
\begin{proof}
Chamber matrices of direct products are Kronecker products.
Tensoring the integral rank-one and dihedral equivalences gives
a diagonal matrix with the direct summand
$D=\diag(E^3,E^2T_m)$. Both $E$ and $T_m$ lie in
$(p,q-1)$, since $T_m(1)=m$. Their gcd in $\Z[q]$ is one since
neither $q-1$ nor $q+1$ divides $T_m$. The ideal $(E,T_m)$
is therefore proper with unit gcd in the local UFD, so is
nonprincipal. Consequently $I_1(D)=E^2(E,T_m)$ is
nonprincipal. Lemma~\ref{cx:inheritance} rules out a Smith
form of the full matrix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cx:classification}]
The Boolean form is the tensor product of $r$ rank-one forms:
its entries are $E^j$ with multiplicity $\binom rj$, a
divisibility chain. Proposition~\ref{cx:dihedral} gives the
other positive cases.

Every connected finite Coxeter diagram with at least three
vertices has a connected three-vertex subdiagram. The finite
connected rank-three diagrams are $A_3,B_3,H_3$. Apply
Theorem~\ref{cx:rank-three}, then the parabolic splitting and
local inheritance. If all irreducible components have rank at
most two, any remaining non-Boolean case has a component
$I_2(m)$, $m\ge3$, and another nontrivial component. Choosing
one simple generator from the latter gives a parabolic
$A_1\times I_2(m)$. Proposition~\ref{cx:product} applies.
\end{proof}

\begin{corollary}\label{cx:nonreflection}
A real arrangement with a localization of type $A_3,B_3$, or
$H_3$ has no integral equal-parameter Smith form, already at
$(3,q-1)$. A localization of type $A_1\times I_2(m)$ likewise
precludes Smith form at $(p,q-1)$ for every prime $p\mid m$.
\end{corollary}

The calculation for $A_3$ can also be verified on the full chamber
matrix. The accompanying \texttt{check\_smith.py} represents a cube
root on the basis $1,\zeta$ and computes the ranks of multiplication
by $M(1+t)$ modulo $t^l$ through $l=4$. These ranks are
$\sum_j c_j\max(l-j,0)$, so second differences recover the counts.
\section{An integral question}
For nonuniform simple oriented matroids, are all equal-parameter
determinantal ideals determined by the unoriented matroid?
The endpoint criterion and the first failed ideal are independent
of orientation, but the higher Schur complements contain more than
their initial Gram matrices.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}